\documentclass[11pt]{amsart}
\usepackage[a4paper,top=2.7cm,bottom=2.7cm,left=2.6cm,right=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amssymb,mathtools,booktabs,array,graphicx,tikz}
\definecolor{mBlue}{HTML}{257DE0}\definecolor{mOrange}{HTML}{F47230}\definecolor{mAqua}{HTML}{00B894}
\definecolor{lnk}{HTML}{1A4FA3}\definecolor{cit}{HTML}{0B7A55}
\usepackage[colorlinks=true,linkcolor=lnk,citecolor=cit,urlcolor=lnk,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Light among mirrors: from Schläfli's double-six to Lehmer's number},pdfauthor={Eren Ercan}}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\renewcommand{\P}{\mathbb P}
\newcommand{\V}{\mathbb V}\newcommand{\T}{\mathbb T}\newcommand{\OO}{\mathcal O}\newcommand{\Sk}{\mathbb S}
\newcommand{\tw}{\mathsf T}\newcommand{\ip}[2]{\langle #1,#2\rangle}\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Pic}{Pic}\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\Bl}{Bl}\DeclareMathOperator{\spn}{span}\DeclareMathOperator{\rk}{rank}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Light among mirrors: from Schläfli's double-six to Lehmer's number},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\title[Light among mirrors]{Light among mirrors: from Schl\"afli's double-six to Lehmer's number}
\author{Eren Ercan}

\email{eren321@gmail.com}
\date{27 December 2026}
\begin{abstract}
A light signal leaves an event $p$ and is scattered at $n$ events by point mirrors in arbitrary motion. Four of these reflection events are joined by light to one further event, and passing from $p$ to that event produces new reflection events, so one signal generates a network of light rays. We determine this network for every $n$. The construction closes in space dimension three and in no other dimension $s\ge2$, and it generates the Coxeter group of type $T_{2,4,n-4}$. The network of seven mirrors consists of $632$ events and $4{,}032$ rays with symmetry group $W(E_7)$, whereas eight mirrors lead to Sakai's elliptic Painlev\'e equation and nine or more to chaos: on the space of all configurations the first dynamical degree of a word in the group is the square of its spectral radius. The key is a linear law for the directions of light. When the directions lie on an elliptic curve, they evolve by automorphisms of a torus which are Bernoulli shifts on their ergodic components, and the least positive entropy is $\log1.28063\ldots$ for nine and ten mirrors and the logarithm of Lehmer's number $1.17628\ldots$ for every $n\ge11$. We prove further that a chain of emission events ordered in time has at most $\lfloor n/4\rfloor$ steps, that the networks with $44$ and $632$ events move although they have more rays than coordinates, and that each network is encoded in one vector bundle of rank two on a rational surface.
\end{abstract}
\maketitle\enlargethispage{4pt}
\vspace{-6mm}
\setcounter{tocdepth}{1}
\tableofcontents

\begin{table}[t]
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}p{10.1cm}l@{}}
\toprule
& Result & \\
\midrule
Dimension & exchanges close for every configuration in $\R^{1,s}$, $s\ge2$, if and only if $s=3$ & \cref{thm:dim}\\
Group & Coxeter type $T_{2,4,n-4}$: finite for $n\le7$, affine for $n=8$, Lorentzian for $n\ge9$ & \cref{thm:group}\\
Linear law & $t_i\mapsto t_i-\tfrac12T$ for the four mirrors used, $t_j\mapsto t_j+\tfrac12T$ for the others & \cref{thm:law}\\
Eight mirrors & directions move with constant speed $\tfrac12\sum t_i$; distances solve the elliptic Painlev\'e equation & \cref{thm:eight}\\
Entropy & least positive value $\log1.28063\ldots$ for $n=9,10$ and $\log1.17628\ldots$ (Lehmer) for $n\ge11$ & \cref{thm:entropy}\\
All configurations & the first dynamical degree of $w$ is $\lambda(w)^2$, at least $1.38363\ldots$ when it exceeds $1$ & \cref{thm:all}\\
Sampling & words of positive entropy are Bernoulli shifts on their ergodic components & \cref{thm:bernoulli}\\
Causality & at most $\lfloor n/4\rfloor$ successive steps forward in time, and this is attained & \cref{thm:causal}\\
Mobility & the networks for $n=5,6,7$ move in $3n+4$ dimensions; for $n=7$ there are $1{,}529$ dependent rays & \cref{thm:mobility}\\
Structure & each network, with all its events, comes from one vector bundle of rank two & \cref{thm:bundle}\\
\bottomrule
\end{tabular}
\medskip
\caption{Main results.}\label{tab:results}
\end{table}

\section{Introduction}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{network.jpg}
\caption{The $632$ events and $4{,}032$ light rays generated by seven mirrors, in two projections. Green points are the $56$ reflection events, violet points the $576$ emission events. Events are drawn at their positions in $S^3$, the space of the conformal compactification of $\R^{1,3}$, where every light ray is an arc of a great circle.}
\label{fig:network}
\end{figure}

\subsection{Echoes}
Let $x\cdot y=x_0y_0-x_1y_1-x_2y_2-x_3y_3$ on $\R^{1,3}$. Two distinct events $x,y$ are \emph{joined by light} if
\begin{equation}\label{eq:light}
(x-y)\cdot(x-y)=0 .
\end{equation}
A signal leaves an event $p$ and is scattered at events $q_1,\dots,q_n$ by point mirrors, which send light on in every direction. The mirrors may move in any way, because \eqref{eq:light} involves the events of reflection alone. We call $p$ the emission event and $q_1,\dots,q_n$ the reflection events.

Four reflection events $q_i$, $i\in I$, in general position are joined by light to exactly two events. One of them is $p$, and we write $p_I$ for the other. When the signals run forward in time, $p_I$ is the place and moment at which the echoes from the four mirrors coincide.

\begin{example}\label[example]{ex:five}
Take five mirrors at rest at
\[
(-3,0,-4),\quad(-1,2,2),\quad(0,3,-4),\quad(2,2,1),\quad(-3,4,0)
\]
and a signal sent from the origin at time $0$. The echoes from the four mirrors other than the $i$th coincide at $p_i$, where
\begin{gather*}
p_1:\ \bigl(-\tfrac23,6,-2\bigr)\text{ at time }\tfrac{26}3,\qquad p_2:\ (-2,2,-2)\text{ at }8,\qquad p_3:\ \bigl(-\tfrac43,4,-4\bigr)\text{ at }\tfrac{28}3,\\
p_4:\ \bigl(-\tfrac83,\tfrac83,-\tfrac83\bigr)\text{ at }8,\qquad p_5:\ \bigl(-\tfrac67,\tfrac67,-\tfrac{18}7\bigr)\text{ at }\tfrac{54}7 .
\end{gather*}
If a signal is sent on from each $p_i$, then the five signals meet again, at $q'=(0,4,-3)$ at time $11$. The light has reached $q'$ along $20$ routes of length $11$ (\cref{fig:echo}).
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[black!30,line width=.5pt] (0.971,-5.553) -- (-1.768,-2.994);
\draw[black!30,line width=.5pt] (0.971,-5.553) -- (-4.398,-5.428);
\draw[black!30,line width=.5pt] (0.971,-5.553) -- (-2.357,-3.992);
\draw[black!30,line width=.5pt] (0.971,-5.553) -- (-0.758,-3.393);
\draw[black!30,line width=.5pt] (-2.091,2.140) -- (-7.029,-2.939);
\draw[black!30,line width=.5pt] (-2.091,2.140) -- (-4.398,-5.428);
\draw[black!30,line width=.5pt] (-2.091,2.140) -- (-2.357,-3.992);
\draw[black!30,line width=.5pt] (-2.091,2.140) -- (-0.758,-3.393);
\draw[black!30,line width=.5pt] (-3.622,-5.093) -- (-7.029,-2.939);
\draw[black!30,line width=.5pt] (-3.622,-5.093) -- (-1.768,-2.994);
\draw[black!30,line width=.5pt] (-3.622,-5.093) -- (-2.357,-3.992);
\draw[black!30,line width=.5pt] (-3.622,-5.093) -- (-0.758,-3.393);
\draw[black!30,line width=.5pt] (-3.062,1.538) -- (-7.029,-2.939);
\draw[black!30,line width=.5pt] (-3.062,1.538) -- (-1.768,-2.994);
\draw[black!30,line width=.5pt] (-3.062,1.538) -- (-4.398,-5.428);
\draw[black!30,line width=.5pt] (-3.062,1.538) -- (-0.758,-3.393);
\draw[black!30,line width=.5pt] (-3.859,-0.854) -- (-7.029,-2.939);
\draw[black!30,line width=.5pt] (-3.859,-0.854) -- (-1.768,-2.994);
\draw[black!30,line width=.5pt] (-3.859,-0.854) -- (-4.398,-5.428);
\draw[black!30,line width=.5pt] (-3.859,-0.854) -- (-2.357,-3.992);
\draw[mBlue,line width=1.1pt] (-0.000,0.000) -- (0.971,-5.553);
\draw[mBlue,line width=1.1pt] (-0.000,0.000) -- (-2.091,2.140);
\draw[mBlue,line width=1.1pt] (-0.000,0.000) -- (-3.622,-5.093);
\draw[mBlue,line width=1.1pt] (-0.000,0.000) -- (-3.062,1.538);
\draw[mBlue,line width=1.1pt] (-0.000,0.000) -- (-3.859,-0.854);
\draw[mOrange,line width=1.1pt] (-7.029,-2.939) -- (-4.830,-3.918);
\draw[mOrange,line width=1.1pt] (-1.768,-2.994) -- (-4.830,-3.918);
\draw[mOrange,line width=1.1pt] (-4.398,-5.428) -- (-4.830,-3.918);
\draw[mOrange,line width=1.1pt] (-2.357,-3.992) -- (-4.830,-3.918);
\draw[mOrange,line width=1.1pt] (-0.758,-3.393) -- (-4.830,-3.918);
\fill[white] (0.971,-5.553) circle (.12); \fill[mAqua] (0.971,-5.553) circle (.095);
\fill[white] (-2.091,2.140) circle (.12); \fill[mAqua] (-2.091,2.140) circle (.095);
\fill[white] (-3.622,-5.093) circle (.12); \fill[mAqua] (-3.622,-5.093) circle (.095);
\fill[white] (-3.062,1.538) circle (.12); \fill[mAqua] (-3.062,1.538) circle (.095);
\fill[white] (-3.859,-0.854) circle (.12); \fill[mAqua] (-3.859,-0.854) circle (.095);
\fill[white] (-7.029,-2.939) circle (.085); \fill[black!55] (-7.029,-2.939) circle (.06);
\fill[white] (-1.768,-2.994) circle (.085); \fill[black!55] (-1.768,-2.994) circle (.06);
\fill[white] (-4.398,-5.428) circle (.085); \fill[black!55] (-4.398,-5.428) circle (.06);
\fill[white] (-2.357,-3.992) circle (.085); \fill[black!55] (-2.357,-3.992) circle (.06);
\fill[white] (-0.758,-3.393) circle (.085); \fill[black!55] (-0.758,-3.393) circle (.06);
\fill[white] (-0.000,0.000) circle (.12); \fill[mBlue] (-0.000,0.000) circle (.095);
\fill[white] (-4.830,-3.918) circle (.12); \fill[mOrange] (-4.830,-3.918) circle (.095);
\node[right,font=\footnotesize,inner sep=3.2pt] at (-0.000,0.000) {$p$, time $0$};
\node[below left,font=\footnotesize,inner sep=3.2pt] at (-4.830,-3.918) {$q'$, time $11$};
\node[right,font=\footnotesize,inner sep=3.2pt] at (0.971,-5.553) {$q_1$};
\node[above,font=\footnotesize,inner sep=3.2pt] at (-2.091,2.140) {$q_2$};
\node[below,font=\footnotesize,inner sep=3.2pt] at (-3.622,-5.093) {$q_3$};
\node[above,font=\footnotesize,inner sep=3.2pt] at (-3.062,1.538) {$q_4$};
\node[above left,font=\footnotesize,inner sep=3.2pt] at (-3.859,-0.854) {$q_5$};
\node[left,font=\footnotesize,inner sep=3.2pt] at (-7.029,-2.939) {$p_1$};
\node[above,font=\footnotesize,inner sep=3.2pt] at (-1.768,-2.994) {$p_2$};
\node[below,font=\footnotesize,inner sep=3.2pt] at (-4.398,-5.428) {$p_3$};
\node[below,font=\footnotesize,inner sep=3.2pt] at (-2.357,-3.992) {$p_4$};
\node[above right,font=\footnotesize,inner sep=3.2pt] at (-0.758,-3.393) {$p_5$};
\end{tikzpicture}
\caption{\cref{ex:five}. Blue: from $p$ to the five mirrors. Grey: each $p_i$ receives the echoes of four mirrors at one moment. Orange: signals sent on from $p_1,\dots,p_5$ meet at $q'$. The $12$ events and $30$ rays form a double-six.}
\label{fig:echo}
\end{figure}

The last coincidence is a property of three-dimensional space.

\begin{theorem}[Dimension]\label{thm:dim}
Let $s\ge2$, and let $q_1,\dots,q_{s+2}$ be events of $\R^{1,s}$ in general position which are joined by light to an event $p$. For each $i$ let $p_i$ be the second event joined by light to all $q_k$, $k\ne i$. The events $p_1,\dots,p_{s+2}$ are joined by light to a common further event for all choices of $q_1,\dots,q_{s+2}$ if and only if $s=3$.
\end{theorem}

The proof in \cref{sec:dim} reduces the statement to $s-1=2$: inversion of the $s+1$ coordinates of a light cone with respect to $s+1$ of its rays produces a hypersurface of degree $s-1$, and a light cone has degree $2$.

From now on $s=3$. For a set $I$ of four indices, \cref{thm:dim} turns $c=(p;q_1,\dots,q_n)$ into a new configuration
\begin{equation}\label{eq:exchange}
\sigma_I(c)=(p_I;q_1',\dots,q_n'),\qquad q_i'=q_i\ (i\in I),
\end{equation}
where for $j\notin I$ the event $q_j'$ is the one joined by light to the five second events belonging to the four-element subsets of $I\cup\{j\}$. We call $\sigma_I$ the \emph{exchange} on $I$. It is an involution. All events obtained from $c$ by repeated exchanges form the \emph{network} of $c$.

\subsection{Results}
Let $W_n$ be the Coxeter group whose diagram $T_{2,4,n-4}$ is
\begin{equation}\label{eq:diagram}
\begin{tikzpicture}[baseline=-1mm,x=1.02cm,y=.85cm]
\draw[line width=.6pt] (1,0)--(5.45,0) (6.25,0)--(7,0) (4,0)--(4,-1); \node at (5.87,0) {$\cdots$};
\foreach \x/\l in {1/s_1,2/s_2,3/s_3,4/s_4,5/s_5,7/s_{n-1}} {\fill[white] (\x,0) circle (.085); \draw[line width=.7pt,fill=mBlue!25] (\x,0) circle (.085); \node[above=2pt,font=\small] at (\x,0) {$\l$};}
\draw[line width=.7pt,fill=mOrange!55] (4,-1) circle (.085); \node[right=2pt,font=\small] at (4,-1) {$\sigma=\sigma_{\{1,2,3,4\}}$};
\end{tikzpicture}
\end{equation}
where $s_i$ interchanges $q_i$ and $q_{i+1}$.

\begin{theorem}[Group]\label{thm:group}
Let $n\ge5$. On general configurations the exchanges and permutations define an action of $W_n$, with the relations given by \eqref{eq:diagram}.
\begin{enumerate}
\item For $n=5,6,7$ the group is $W(A_5)$, $W(D_6)$, $W(E_7)$. The network is finite, and its numbers of events and rays are those of \cref{tab:numbers}.
\item For $n=8$ the group is the affine Weyl group of type $\widetilde E_7$. The network is infinite. The number of configurations reached by at most $k$ exchanges, up to conformal maps and order, grows like $k^7$.
\item For $n\ge9$ this number grows exponentially.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lllrrrl@{}}
\toprule
mirrors & group & events & rays & coordinates & freedom & exchanges on directions\\
\midrule
$5$ & $W(A_5)$ & $6+6=12$ & $30$ & $48$ & $19$ & periodic\\
$6$ & $W(D_6)$ & $32+12=44$ & $192$ & $176$ & $22$ & periodic\\
$7$ & $W(E_7)$ & $576+56=632$ & $4{,}032$ & $2{,}528$ & $25$ & periodic\\
$8$ & $W(\widetilde E_7)$ & infinite & & & & linear growth, entropy $0$\\
$9$, $10$ & $W(T_{2,4,n-4})$ & infinite & & & & least entropy $\log1.28063\ldots$\\
$\ge11$ & $W(T_{2,4,n-4})$ & infinite & & & & least entropy $\log1.17628\ldots$\\
\bottomrule
\end{tabular}
\medskip
\caption{The networks. Events are counted as emission events plus reflection events.}\label{tab:numbers}
\end{table}

The key to all cases is that light acts linearly on its own directions. The directions of the reflection events seen from $p$ are points of the celestial sphere $\C\cup\{\infty\}$. Let $\wp$ be the Weierstrass function with periods $1$ and $\tau\in i\R_{>0}$, and let $\theta\in i\R$ with $4\theta\notin\Z+\Z\tau$. The points $\wp(t+\theta)$, $t\in\R$, form a closed curve on the celestial sphere, the real part of a curve of bidegree $(2,2)$.

\begin{theorem}[Linear law]\label{thm:law}
Let the directions of $q_1,\dots,q_n$ seen from $p$ be $z_i=\wp(t_i+\theta)$ with $t_i\in\R$. Up to a M\"obius transformation, the directions of $q_1',\dots,q_n'$ seen from $p_I$ are $z_i'=\wp(t_i'+\theta)$, where
\begin{equation}\label{eq:law}
t_i'=t_i-\tfrac12T\quad(i\in I),\qquad t_j'=t_j+\tfrac12T\quad(j\notin I),\qquad T=\sum_{i\in I}t_i .
\end{equation}
\end{theorem}

At most eight general directions always lie on a curve of bidegree $(2,2)$, and for eight directions the curve is unique. \cref{thm:curve} states the law on every such curve in terms of its group structure. The maps \eqref{eq:law} are reflections for the quadratic form
\begin{equation}\label{eq:form}
\ip uu=\sum_{i=1}^nu_i^2-\frac18\Bigl(\sum_{i=1}^nu_i\Bigr)^2,\qquad \ip{(1,\dots,1)}{(1,\dots,1)}=\frac{n(8-n)}8 ,
\end{equation}
on linear functions $u=\sum u_it_i$. It is positive definite for $n\le7$, degenerate for $n=8$ and Lorentzian for $n\ge9$. This sign separates the three regimes of \cref{fig:strands}. For seven mirrors the group contains $t\mapsto-t$. It belongs to the emission event farthest from $p$, five exchanges away, and from there the seven mirrors are seen in the mirror image of their original directions (\cref{cor:mirror}).

\begin{figure}[t]
\centering
\input{strands.tex}
\caption{One rule for seven, eight and nine mirrors: exchange on the first four mirrors of a queue, then move the first mirror to its end. Each point is the position $t_i$ of a mirror on the curve of directions after $k$ exchanges, computed from \eqref{eq:law}. Three mirrors are coloured. The initial positions agree in the three panels.}
\label{fig:strands}
\end{figure}

\begin{theorem}[Eight mirrors]\label{thm:eight}
Let $n=8$ and $\Sigma=t_1+\dots+t_8$.
\begin{enumerate}
\item $\Sigma$ is invariant under all exchanges.
\item Call an exchange on $\{1,2,3,4\}$ followed by one on $\{5,6,7,8\}$ a round. After $k$ rounds the directions are
\[
\wp\bigl(t_i+\tfrac k2\Sigma+\theta\bigr)\ (i\le4),\qquad \wp\bigl(t_i-\tfrac k2\Sigma+\theta\bigr)\ (i\ge5),
\]
up to a M\"obius transformation. They return after $m$ rounds if and only if $m\Sigma\in\Z$.
\item The distances of the reflection events evolve by Sakai's elliptic Painlev\'e equation, and a round is a translation by a root of $E_8^{(1)}$.
\end{enumerate}
\end{theorem}

Part (2) is a closure theorem of Poncelet type: if the directions return for one configuration, they return after the same number of rounds for every configuration with the same $\Sigma$.

For fixed $\wp$ and $\theta$ the directions depend on $t$ modulo $L=\Z^n+\Z(\tfrac12,\dots,\tfrac12)$, and \eqref{eq:law} defines automorphisms of the torus $\T^n=\R^n/L$. Let $\lambda(w)$ be the spectral radius of $w\in W_n$ on $\R^n$.

\begin{theorem}[Entropy]\label{thm:entropy}
The topological entropy of $w\in W_n$ on $\T^n$ is $\log\lambda(w)$. It is $0$ for all $w$ if $n\le8$. The least positive value is
\[
\log1.2806381\ldots\quad(n=9,10),\qquad \log1.1762808\ldots\quad(n\ge11),
\]
the logarithms of the largest roots of
\[
x^8-x^5-x^4-x^3+1\qquad\text{and}\qquad x^{10}+x^9-x^7-x^6-x^5-x^4-x^3+x+1 .
\]
The second polynomial is Lehmer's \cite{Le}. The first value is attained by the queue of \cref{fig:strands} with nine mirrors, and for ten mirrors by leaving one of them out of the queue. The second is attained by eleven mirrors, one of which takes part in every exchange while the other ten form a queue.
\end{theorem}

For $n\ge9$ the directions of a general configuration do not lie on a common curve of bidegree $(2,2)$. The growth rate persists.

\begin{theorem}[All configurations]\label{thm:all}
Let $w\in W_n$. The first dynamical degree of $w$ on the variety of all configurations of $n$ mirrors up to conformal maps is $\lambda(w)^2$. Its least value larger than $1$ is $1.6400340\ldots$ for $n=9,10$ and $1.3836365\ldots$, the square of Lehmer's number, for $n\ge11$.
\end{theorem}

The reason is that the N\'eron--Severi space of the configuration space of directions is the second symmetric power of a root lattice (\cref{prop:sym}).

\begin{theorem}[Sampling]\label{thm:bernoulli}
Let $w\in W_n$ with $\lambda(w)>1$. There are $m\ge1$, an even number $d$ and a $d$-dimensional subtorus of $\T^n$ such that $w^m$ maps each coset of the subtorus to itself and is there, with respect to Haar measure, isomorphic to a Bernoulli shift of entropy $m\log\lambda(w)$. For almost every $t\in\T^n$ the directions of light under iteration of $w^m$ are equidistributed with respect to this measure.
\end{theorem}

Light among nine mirrors is therefore a sampler: up to a measurable isomorphism it produces independent identically distributed trials. For the queue one has $m=2$, $d=8$, and each exchange contributes $\log_21.28063\ldots=0.3568\ldots$ bits.

The time order of Minkowski space gives a bound of a different kind. Write $x\ll y$ if $y-x$ is future timelike.

\begin{theorem}[Causality]\label{thm:causal}
Let $c_0,c_1,\dots,c_m$ be configurations with $n$ reflection events, each obtained from the one before by an exchange, whose emission events satisfy $p(c_0)\ll p(c_1)\ll\dots\ll p(c_m)$. Then $m\le\lfloor n/4\rfloor$, and for every $n$ there are such chains with $m=\lfloor n/4\rfloor$.
\end{theorem}

\begin{theorem}[Mobility]\label{thm:mobility}
For $n=5,6,7$ the solutions of the equations \eqref{eq:light} for all rays of the network form, near a general network, a manifold of dimension $3n+4$. The rank of the equations is $29$, $154$, $2{,}503$, so that $1$, $38$, $1{,}529$ of the rays are dependent on the others.
\end{theorem}

For six and seven mirrors the number of rays exceeds the number of coordinates, and the network moves nevertheless. The conformal group accounts for $15$ dimensions, so the networks have $4$, $7$ and $10$ dimensions of changing shape.

\begin{theorem}[Structure]\label{thm:bundle}
To a general configuration $c$ with $n\ge5$ belong a blow-up $S$ of $\P^1\times\P^1$ in $n$ points and a vector bundle $V$ of rank two on $S$ with $c_1(V)=-K_S+\alpha$ and $c_2(V)=1$, where $\alpha=f_1-f_2$ is the difference of the rulings. The twistor space of $\R^{1,3}$ is $H^1(S,V\otimes\OO(K_S+\alpha))$, of dimension four. All configurations of the network of $c$ have the same $S$ and $V$. Its emission events are the kernels of the maps induced by line bundle quotients of $V$, and its reflection events are the kernels of restriction to exceptional curves.
\end{theorem}

\subsection{Earlier work}
In the Klein correspondence the events of complexified Minkowski space are the lines of $\P^3$, and two events are joined by light if and only if the lines meet \cite{Pe}. Exchanging $p$ for $p_I$ replaces a transversal of four lines by the second one. The $12$ events of \cref{ex:five} are Schl\"afli's double-six \cite{Sch}. The case $n=6$, with $44$ lines, is Grace's extension of the double-six \cite{Gr}. Hirschfeld \cite{Hi} constructed the $632$ lines for $n=7$ and mentions eight lines as the next case. Longuet-Higgins \cite{LH} related such configurations to polytopes. Cremona actions of the groups $T_{p,q,r}$ on point sets go back to Coble \cite{Co} and are developed in \cite{DO,Mu}. Takenawa \cite{Ta} studied the group $W(\widetilde E_7)$ on eight points of $\P^3$ and its reduction to $\P^1\times\P^1$, and Kajiwara, Masuda, Noumi, Ohta and Yamada \cite{KMNOY} parametrized such actions by elliptic curves. Atkinson \cite{At} studied integrability on the related polytopes and tessellations. Sakai's theory \cite{Sa} places the elliptic Painlev\'e equation at the top of the discrete Painlev\'e equations. McMullen \cite{Mc1} proved that $\lambda(w)=1$ or $\lambda(w)\ge1.17628\ldots$ in every Coxeter group and realized Coxeter elements by automorphisms of blow-ups of $\P^2$ \cite{Mc2}; for products of projective spaces see \cite{PZ}.

\subsection{Conventions}
\emph{General} means outside a countable union of proper algebraic subsets of the space of configurations; this set of exceptions has measure zero. Configurations are called equivalent if a conformal map carries one to the other, up to the order of the reflection events.

\section{Events as null vectors}\label{sec:null}

Let $\R^{1,s}$ carry the form $x\cdot y=x_0y_0-\sum_{i\ge1}x_iy_i$. Put $\V=\R^{1,s}\oplus\R e_0\oplus\R e_\infty$, where $e_0,e_\infty$ are null, orthogonal to $\R^{1,s}$, and $e_0\cdot e_\infty=1$. The signature of $\V$ is $(2,s+1)$. The map
\begin{equation}\label{eq:lift}
X(x)=x+e_0-\tfrac12(x\cdot x)\,e_\infty,\qquad X(x)\cdot X(y)=-\tfrac12(x-y)\cdot(x-y),
\end{equation}
sends events to null vectors, and two events are joined by light if and only if their null vectors are orthogonal. The null lines of $\V$ form the conformal compactification of $\R^{1,s}$. We call every null line an event and use one letter for an event and for a vector spanning it. The group $O(\V)$ acts by conformal maps.

For an event $p$ the quotient $p^\perp/p$ is a Minkowski space of signature $(1,s)$. The \emph{direction} of an event $q$ joined by light to $p$ is the null line spanned by $q$ in $p^\perp/p$. For $p=X(0)$ and $q=X(v)$ it is the line of $v$.

\begin{definition}
A configuration $c=(p;q_1,\dots,q_n)$ consists of an event $p$ and events $q_i$ joined by light to $p$, such that the directions of any $s+1$ of the $q_i$ are linearly independent.
\end{definition}

\begin{lemma}\label[lemma]{lem:second}
Let $|I|=s+1$ and $U=\spn(q_i:i\in I)$. The form on $U$ has signature $(1,s)$, and $U^\perp$ contains exactly two null lines, $p$ and a second event $p_I$. Let $G=(q_i\cdot q_k)_{i,k\in I}$, let $(q^i)$ be the basis of $U$ dual to $(q_i)$, and let $d_i=q^i\cdot q^i=(G^{-1})_{ii}$. Then $G_{ik}\ne0$ for $i\ne k$, and $d_i<0$.
\end{lemma}
\begin{proof}
The projection $U\to p^\perp/p$ is an isometry onto. Hence $U^\perp$ has signature $(1,1)$ and contains two null lines. Independent null vectors of a Lorentzian space are not orthogonal, so $G_{ik}\ne0$. The span of the $q_k$, $k\ne i$, contains two independent null vectors, so it is Lorentzian, and $q^i$ is orthogonal to it.
\end{proof}

We scale so that $p\cdot p_I=1$. Since $p^\perp=U\oplus\R p$, every $q_j$ with $j\notin I$ has the form
\begin{equation}\label{eq:qj}
q_j=\sum_{i\in I}\nu_i\,q_i-h\,p ,\qquad h=-q_j\cdot p_I ,\quad \nu_i=q_j\cdot q^i .
\end{equation}
Here $\nu_i\ne0$, since the directions of $q_j$ and of $q_k$, $k\in I\setminus\{i\}$, are independent. The number $h$ vanishes if and only if $q_j$ is joined by light to $p_I$.

\begin{lemma}\label[lemma]{lem:closing}
Let $h\ne0$. The second event belonging to $(I\setminus\{i\})\cup\{j\}$ is
\begin{equation}\label{eq:pi}
p_i=p_I+\frac h{\nu_i}\,q^i-\frac{h^2d_i}{2\nu_i^2}\,p ,
\end{equation}
and up to scale the only vector orthogonal to $p_I$ and to all $p_i$, $i\in I$, is
\begin{equation}\label{eq:closing}
q'=p_I+\frac h2\sum_{i\in I}\frac{d_i}{\nu_i}\,q_i .
\end{equation}
\end{lemma}
\begin{proof}
We have $p_i\cdot q_k=0$ for $k\in I\setminus\{i\}$, $p_i\cdot q_j=-h+\frac h{\nu_i}\nu_i=0$ and $p_i\cdot p_i=\frac{h^2d_i}{\nu_i^2}-\frac{h^2d_i}{\nu_i^2}=0$. A vector orthogonal to $p_I$ is $xp_I+u$ with $u\in U$, and
\[
(xp_I+u)\cdot p_i=-\frac{xh^2d_i}{2\nu_i^2}+\frac h{\nu_i}\,u\cdot q^i=0\quad(i\in I)\iff u=\frac{xh}2\sum_{i\in I}\frac{d_i}{\nu_i}q_i .\qedhere
\]
\end{proof}

\section{Dimension three}\label{sec:dim}

By \eqref{eq:qj} and \eqref{eq:closing},
\begin{equation}\label{eq:FF}
\tfrac12\,q_j\cdot q_j=F(\nu)=\sum_{i<k}G_{ik}\,\nu_i\nu_k,\qquad
\frac2{h^2}\Bigl(\prod_{l\in I}\nu_l\Bigr)(q'\cdot q')=F^*(\nu)=\sum_{i<k}G_{ik}d_id_k\prod_{l\ne i,k}\nu_l .
\end{equation}
The light cone is $\{F=0\}$, of degree $2$. Its image under inversion of the $s+1$ coordinates is $\{F^*=0\}$ up to scaling of the coordinates, of degree $s-1$. The vector $q'$ is an event if and only if $F^*(\nu)=0$.

\begin{proof}[Proof of \cref{thm:dim}]
Fix $q_1,\dots,q_{s+1}$. The claim is that $F^*$ vanishes on $\{F=0\}$ if and only if $s=3$. All coefficients of $F$ and $F^*$ are nonzero by \cref{lem:second}.

Let $s=3$. A symmetric $3\times3$ matrix with zero diagonal and entries $a,b,c$ has determinant $2abc$, so $d_1\det G=2G_{23}G_{24}G_{34}$, and similarly for $d_2,d_3,d_4$. Hence
\begin{equation}\label{eq:kappa}
G_{12}d_1d_2=\varkappa\,G_{34},\qquad \varkappa=\frac{4\,G_{12}G_{13}G_{14}G_{23}G_{24}G_{34}}{(\det G)^2},
\end{equation}
and the same with the indices permuted. Therefore $F^*=\varkappa F$, and $q'$ is an event for every choice of $q_5$.

Let $s=2$. Then $F^*$ is a nonzero linear form, and a linear form does not vanish on the conic $\{F=0\}$, which spans the plane.

Let $s\ge4$. The quadratic form $F$ is nondegenerate in at least three variables, hence irreducible, and its real zeros are Zariski dense in $\{F=0\}$. If $F^*$ vanished there, then $F^*=FR$ for a polynomial $R$. Each variable has degree at most $1$ in $F^*$ and degree $1$ in $F$, so it has degree $0$ in $R$. Thus $R$ is constant and $s-1=\deg F^*=2$, a contradiction.
\end{proof}

\begin{remark}\label[remark]{rem:twelve}
For $s=3$ and $I=\{1,2,3,4\}$, $j=5$, the six events $p,p_I,p_1,\dots,p_4$ and the six events $q_1,\dots,q_5,q'$ satisfy
\[
p\perp q_1,\dots,q_5;\qquad p_I\perp q_1,\dots,q_4,q';\qquad p_i\perp q_k\ (k\in I\setminus\{i\}),\ q_5,\ q' .
\]
Each of the twelve events is joined by light to all events of the other six but one, so the pattern is symmetric in all twelve. In particular it can be generated from $p_I$ and $q_1,\dots,q_4,q'$.
\end{remark}

\section{The group}\label{sec:group}

Let $s=3$. By \cref{lem:closing} the exchange \eqref{eq:exchange} is given for $j\notin I$ by
\begin{equation}\label{eq:rule}
q_j=\sum_{i\in I}\nu_{ji}\,q_i-h_j\,p\quad\longmapsto\quad q_j'=p_I+\frac{h_j}2\sum_{i\in I}\frac{d_i}{\nu_{ji}}\,q_i .
\end{equation}
It is a birational map of the irreducible variety of configurations, and it is an involution by \cref{rem:twelve}. For a general configuration all words in exchanges and permutations are defined.

\begin{lemma}[Inversion]\label[lemma]{lem:inversion}
Consider the points $q_1,\dots,q_n,p$ of $\P(p^\perp)\cong\P^4$ up to projective maps. In coordinates $x_1,\dots,x_5$ for which $q_i$ $(i\in I)$ and $p$ are the coordinate points, $\sigma_I$ acts on the other points by $x\mapsto(x_1^{-1}:\dots:x_5^{-1})$.
\end{lemma}
\begin{proof}
By \eqref{eq:rule} the coordinates $(\nu_{j1}:\dots:\nu_{j4}:-h_j)$ of $q_j$ in the basis $q_i,p$ become $(d_1\nu_{j1}^{-1}:\dots:d_4\nu_{j4}^{-1}:2h_j^{-1})$ in the basis $q_i,p_I$. The factors $d_1,\dots,d_4,-2$ do not depend on $j$.
\end{proof}

\begin{proposition}\label[proposition]{prop:relations}
Let $\sigma=\sigma_{\{1,2,3,4\}}$. Then $\sigma^2=1$, $\sigma s_i=s_i\sigma$ for $i\ne4$, and $(\sigma s_4)^3=1$. Hence $W_n$ acts on general configurations.
\end{proposition}
\begin{proof}
The first two relations are clear. For the third we show $\sigma s_4\sigma(c)=s_4\sigma s_4(c)$. Let $p_i$ be the second event belonging to $\{1,\dots,5\}\setminus\{i\}$, and let $q'$ be the event joined by light to $p_1,\dots,p_5$. By \cref{rem:twelve},
\begin{align*}
c&=(p;q_1,q_2,q_3,q_4,q_5,\dots)\overset{\sigma}\longmapsto(p_5;q_1,q_2,q_3,q_4,q',\dots)\overset{\sigma s_4}\longmapsto(p_4;q_1,q_2,q_3,q',q_5,\dots),\\
c&\overset{s_4}\longmapsto(p;q_1,q_2,q_3,q_5,q_4,\dots)\overset{\sigma}\longmapsto(p_4;q_1,q_2,q_3,q_5,q',\dots)\overset{s_4}\longmapsto(p_4;q_1,q_2,q_3,q',q_5,\dots).
\end{align*}
So the emission events and the first five reflection events agree. For the others choose the coordinates of \cref{lem:inversion} for $I=\{1,2,3,4\}$ so that $q_5=(1:1:1:1:1)$, and let $y=(x_1,x_2,x_3,x_5)/x_4$. Then
\[
\sigma:\ y\mapsto\frac1y,\qquad s_4:\ y\mapsto1-y,\qquad \sigma s_4:\ y\mapsto\frac1{1-y},
\]
coordinate by coordinate. The last map has order three, so $\sigma s_4\sigma(c)$ and $s_4\sigma s_4(c)$ are projectively equivalent as tuples of points of $\P(p_4^\perp)$. A projective map which fixes the six points $p_4,q_1,q_2,q_3,q',q_5$, no five of them in a hyperplane, is the identity.
\end{proof}

The relation of order three between an exchange and a transposition is thus the action of the symmetric group $S_3$ on the cross ratio.

\begin{proposition}\label[proposition]{prop:cosets}
Let $W'\subset W_n$ be generated by $\sigma,s_2,\dots,s_{n-1}$; it has type $T_{2,3,n-4}$. The emission event of $wc$ depends only on the coset $S_nw$, and its first reflection event only on the coset $W'w$. For $n=5,6,7$ the network has at most
\[
\frac{|W_n|}{n!}=6,\ 32,\ 576\ \text{ emission events and }\ \frac{|W_n|}{|W'|}=6,\ 12,\ 56\ \text{ reflection events}.
\]
\end{proposition}
\begin{proof}
Permutations do not change $p$, and $\sigma,s_2,\dots,s_{n-1}$ do not change $q_1$. The orders are $|W(A_5)|=720$, $|W(D_6)|=23040$, $|W(E_7)|=2903040$ and $|W'|=|W(A_4)|=120$, $|W(D_5)|=1920$, $|W(E_6)|=51840$.
\end{proof}

\begin{proof}[Proof of \cref{thm:group}\,\textup{(1)}]
It remains to show that these events are pairwise different and that the only pairs joined by light are the pairs $p(wc),q_i(wc)$; there are $n|W_n|/n!=30,192,4032$ of them. By \eqref{eq:rule} all events are rational functions of $c$ with coefficients in $\Z[\frac12]$. So it suffices to find one configuration over the field with $\ell=2^{61}-1$ elements for which different events have different null lines and the other pairs have nonzero products. The program \texttt{events.py} in the ancillary files generates the networks from random configurations over this field and checks all pairs.
\end{proof}

The number of emission events first reached after $k=0,1,2,\dots$ exchanges is
\begin{equation}\label{eq:counts}
\begin{array}{r@{\quad}l}
n=5: & 1,\ 5\\
n=6: & 1,\ 15,\ 15,\ 1\\
n=7: & 1,\ 35,\ 245,\ 259,\ 35,\ 1\\
n=8: & 1,\ 70,\ 1610,\ 13902,\ 74746,\ \dots\\
n=9: & 1,\ 126,\ 6930,\ 224238,\ \dots
\end{array}
\end{equation}
Every emission event of the network of seven mirrors is reached from every other by at most five exchanges.

\section{The linear law}\label{sec:law}

\subsection{The law on a curve of bidegree \texorpdfstring{$(2,2)$}{(2,2)}}
We complexify. The null lines of $p^\perp/p$ form a smooth quadric surface $\Sk_p\cong\P^1\times\P^1$ in $\P^3$, whose real points are the celestial sphere of $p$. The space $\V_\C$ has two families $\mathcal A,\mathcal B$ of three-dimensional isotropic subspaces, interchanged by the elements of determinant $-1$ of $O(\V_\C)$. The members $\Pi\ni p$ of the two families correspond to the lines $\P(\Pi/p)$ of the two rulings of $\Sk_p$. This labels the rulings of all quadrics $\Sk_p$ consistently.

Let $e_i\in\Sk_p$ be the direction of $q_i$, and let $E\subset\Sk_p$ be a smooth curve of bidegree $(2,2)$ containing $e_1,\dots,e_n$. It has genus one. Let $a,b\in\Pic^2(E)$ be the classes cut out by the lines of type $\mathcal A$ and $\mathcal B$. Then $a+b$ is the class of a plane section.

\begin{theorem}\label{thm:curve}
Let $|I|=4$ and $\omega=a+b-\sum_{i\in I}e_i\in\Pic^0(E)$. Then $\omega\ne0$. The directions $e_i'$ of the events $q_i'$ seen from $p_I$ lie on a smooth curve $E'\subset\Sk_{p_I}$ of bidegree $(2,2)$, and there is an isomorphism $E'\cong E$ under which
\begin{equation}\label{eq:curve}
a'=a+\omega,\qquad b'=b+\omega,\qquad e_i'=e_i+\omega\ (i\in I),\qquad e_j'=e_j\ (j\notin I).
\end{equation}
\end{theorem}

\begin{figure}[t]
\centering
\input{curve.tex}
\caption{Where the law comes from. The plane through $e_2,e_3,e_4$ cuts the celestial sphere in a circle. It meets the curve $E$ of directions in a fourth point, which is $e_1+\omega$. Inversion contracts this circle to one point, the new direction of $q_1$.}
\label{fig:curve}
\end{figure}

\begin{proof}
Let $I=\{1,2,3,4\}$. The points $e_1,\dots,e_4$ are not coplanar, so $\omega\ne0$.

\emph{Coordinates.} The space $U=\spn(q_1,\dots,q_4)$ is mapped isometrically onto $p^\perp/p$ and onto $p_I^\perp/p_I$. We use the coordinates $\nu$ of $U$ with respect to $q_1,\dots,q_4$ for both quadrics, so both become $\Sk=\{F=0\}\subset\P^3$, and $e_1,\dots,e_4$ are the coordinate points. By \eqref{eq:rule} and \eqref{eq:kappa}
\[
e_j'=\kappa(e_j)\quad(j\notin I),\qquad \kappa(\nu)=(d_1/\nu_1:\dots:d_4/\nu_4),\qquad \kappa(\Sk)=\Sk .
\]
The reflection of $\V$ in the vector $p-p_I$ interchanges $p$ and $p_I$, fixes $U$ and has determinant $-1$. Hence the identification of $\Sk_p$ with $\Sk_{p_I}$ through $U$ interchanges the labels $\mathcal A$ and $\mathcal B$.

\emph{The curve.} The map $\kappa$ is given by the cubics $d_i\prod_{k\ne i}\nu_k$. They have no common zero on $E$ outside $e_1,\dots,e_4$, because an edge of the coordinate tetrahedron meets $\Sk$ in two coordinate points only. At $e_m$ the three functions $\nu_k$, $k\ne m$, vanish, and at least two of them to first order, since otherwise an edge would be tangent to $\Sk$ at $e_m$. So the cubics vanish together to order two at each $e_m$, and with $H=a+b$
\begin{equation}\label{eq:pullback}
\kappa|_E^*\,\OO(1)=3H-2(e_1+e_2+e_3+e_4)=H+2\omega .
\end{equation}
Hence $E'=\kappa(E)$ is a curve of degree $4$ on $\Sk$ which is birational to $E$. A curve of bidegree $(1,3)$ is rational, so $E'$ has bidegree $(2,2)$ and arithmetic genus one, and $\kappa:E\to E'$ is an isomorphism. We use it to identify $E'$ with $E$.

\emph{The points.} For $j\notin I$ this gives $e_j'=e_j$. For $i\in I$ the event $q_i'=q_i$ has direction $e_i$ in $\Sk$, and we need the point $x\in E$ with $\kappa(x)=e_i$. It is the point with $\nu_i(x)=0$ different from $e_k$, $k\in I\setminus\{i\}$ (\cref{fig:curve}). The plane $\nu_i=0$ cuts out the divisor $x+\sum_{k\in I}e_k-e_i\sim H$, so $x=e_i+\omega$.

\emph{The rulings.} The lines of $\Sk$ through $e_1$ are given by
\[
y_2+y_3+y_4=0,\qquad Ay_2y_3+By_2y_4+Cy_3y_4=0,\qquad y_k=G_{1k}\nu_k,
\]
with $A=G_{14}G_{23}$, $B=G_{13}G_{24}$, $C=G_{12}G_{34}$. The ratio $r=y_2/y_3$ is a root of $Br^2+(B+C-A)r+C=0$, and the product of the two roots is $C/B$. Since $G_{12}^2d_2:G_{13}^2d_3:G_{14}^2d_4=C:B:A$, the map $\kappa$ acts by $(y_2:y_3:y_4)\mapsto(C/y_2:B/y_3:A/y_4)$, hence by $r\mapsto(C/B)/r$. So $\kappa$ interchanges the two lines through $e_1$.

Let $\ell$ be the line through $e_1$ of type $\mathcal A$ with respect to $p$, and let $e_1+y\sim a$ be its intersection with $E$. Then $\kappa(\ell)$ is the other line through $e_1$. It meets $E'$ in the direction of $q_1'$ and in $\kappa(y)$, that is, in $(e_1+\omega)+y\sim a+\omega$. With respect to $p$ it has type $\mathcal B$, with respect to $p_I$ it has type $\mathcal A$. So $a'=a+\omega$, and in the same way $b'=b+\omega$.
\end{proof}

\begin{corollary}\label[corollary]{cor:lift}
Let $S$ be the blow-up of $\Sk_p$ in $e_1,\dots,e_n$, with rulings $f_1,f_2$ and exceptional curves $E_1,\dots,E_n$. The inversion $\kappa$ lifts to an isomorphism of $S$ with the corresponding surface of $\sigma_I(c)$. It carries the classes $f_1',f_2',E_1',\dots,E_n'$ of the second surface to the images of $f_1,f_2,E_1,\dots,E_n$ under the reflection $D\mapsto D+(D\cdot\beta)\beta$ in $\beta=f_1+f_2-\sum_{i\in I}E_i$.
\end{corollary}
\begin{proof}
The map $\kappa$ contracts the conic $\{\nu_i=0\}\cap\Sk$ to $e_i$ and replaces $e_i$ by this conic, and it is an isomorphism elsewhere. The class of the conic is $f_1+f_2-\sum_{k\in I}E_k+E_i=E_i+\beta$. The classes of the rulings are determined in the proof of \cref{thm:curve}.
\end{proof}

\begin{proof}[Proof of \cref{thm:law}]
Let $E=\C/(\Z+\Z\tau)$. The map $u\mapsto(\wp(u+\theta),\wp(u-\theta))$ embeds $E$ in $\P^1\times\P^1$ as a curve of bidegree $(2,2)$: two points $u\ne v$ with the same image satisfy $u+v=-2\theta$ and $u+v=2\theta$, and a point where both derivatives vanish satisfies $2(u+\theta)=2(u-\theta)=0$, so both contradict $4\theta\ne0$. For $u=t$ real the two coordinates are complex conjugate, because $\bar\theta=-\theta$, so the point lies on the real celestial sphere and has stereographic coordinate $\wp(t+\theta)$. The fibres of the two projections consist of points with sums $-2\theta$ and $2\theta$. In \cref{thm:curve} this gives
\[
\begin{gathered}
a=-2\theta,\qquad b=2\theta,\qquad e_i=t_i,\qquad\omega=-T,\\
a'=-2\theta-T,\qquad b'=2\theta-T,\qquad e_i'=t_i-T\ (i\in I),\qquad e_j'=t_j\ (j\notin I).
\end{gathered}
\]
Translation of $E$ by $T/2$ adds $T$ to the classes of degree two and $T/2$ to the points. The result is $a'=-2\theta$, $b'=2\theta$ and \eqref{eq:law}. The first coordinate of a direction is the value of a function of degree two with fibres of class $a'$, and this function is $\wp(u+\theta)$ up to a M\"obius transformation.
\end{proof}

\begin{remark}
A change of some $t_i$ by an integer changes $\frac12T$ by a multiple of $\frac12$ and adds the same multiple of $\frac12$ to all $t_i'$ modulo $\Z$. Since $\wp(u+\frac12)$ is a M\"obius transform of $\wp(u)$, the directions depend on $t$ modulo $L=\Z^n+\Z(\frac12,\dots,\frac12)$, and \eqref{eq:law} acts on $\R^n/L$.
\end{remark}

\subsection{Reflections}
Let $\ip uv=\sum u_iv_i-\frac18(\sum u_i)(\sum v_i)$ on linear functions $u=\sum u_it_i$, and let $1_I=\sum_{i\in I}t_i$.

\begin{lemma}\label[lemma]{lem:reflection}
The exchange \eqref{eq:law} acts on linear functions by $u\mapsto u-\ip u{1_I}1_I$, and $\ip{1_I}{1_I}=2$. The functions $\alpha_0=t_1+t_2+t_3+t_4$ and $\alpha_i=t_{i+1}-t_i$ $(1\le i<n)$ have products $\ip{\alpha_i}{\alpha_i}=2$, and $\ip{\alpha_i}{\alpha_k}=-1$ or $0$ according to whether the nodes of \eqref{eq:diagram} are joined.
\end{lemma}
\begin{proof}
$u(t')=u(t)-\frac12T\bigl(\sum_{i\in I}u_i-\sum_{j\notin I}u_j\bigr)$, and $\ip u{1_I}=\sum_{i\in I}u_i-\frac12\sum_iu_i=\frac12\bigl(\sum_{i\in I}u_i-\sum_{j\notin I}u_j\bigr)$. The products follow by inspection.
\end{proof}

So $W_n$ acts on $\R^n$ by the dual of its geometric representation, which is faithful \cite{Hu}. The form \eqref{eq:form} is $\sum u_i^2$ on the hyperplane $\sum u_i=0$ and has the value $n(8-n)/8$ on its orthogonal vector $(1,\dots,1)$. Its signature is $(n,0)$ for $n\le7$, $(7,0)$ with a one-dimensional radical for $n=8$, and $(n-1,1)$ for $n\ge9$.

\begin{corollary}[Mirror image]\label[corollary]{cor:mirror}
Let $n=6$ or $n=7$. Exactly one emission event of the network needs three, respectively five, exchanges to be reached from $p$. Seen from this event the $n$ mirrors appear in the directions in which they are seen from $p$, up to a conformal map which reverses orientation.
\end{corollary}
\begin{proof}
The emission events correspond to the classes in $W_nf_1\subset\Pic S$, where $S$ is the surface of \cref{cor:lift}. Such a class satisfies $f^2=0$, $f\cdot K_S=-2$ and $f\cdot(f_1-f_2)=-1$. If it is fixed by $S_n$, it has the form $(b+1)f_1+bf_2-m\sum E_i$ with $2b(b+1)=nm^2$ and $4b=nm$. The solutions are $f_1$ and
\[
4f_1+3f_2-2\sum E_i\quad(n=6),\qquad 8f_1+7f_2-4\sum E_i\quad(n=7).
\]
By \eqref{eq:counts} there is one emission event which needs three, respectively five, exchanges. It is fixed by $S_n$, so it belongs to the second class. The groups $W(D_6)$ and $W(E_7)$ contain $-1$, which is central, so the emission event of $-1$ is also fixed by $S_n$, and it is the same event. In \cref{thm:curve} the element $-1$ fixes $a-b$ and changes the sign of all differences $e_i-e_j$. Applying the automorphism $u\mapsto-u$ of $E$ we obtain the points $e_1,\dots,e_n$ with the classes $b,a$ in place of $a,b$. These are the original directions with the two rulings interchanged.
\end{proof}

\subsection{Infinite networks}
\begin{proof}[Proof of \cref{thm:group}\,\textup{(2)}, \textup{(3)}]
Let $n\ge8$. The equivalence class of a configuration for which $p,q_1,\dots,q_5$ are in general position in $\P(p^\perp)$ is determined by the coordinates of $q_6,\dots,q_n$ with respect to these six points and by the ratios of the coefficients of the form. These are rational functions of $c$. So it is enough to find one $c$ for which the configurations $wc$ with $w$ in different cosets of $S_n\backslash W_n$ are pairwise inequivalent. Take $\tau\ne i$, directions $\wp(t_i+\theta)$ with $1,t_1,\dots,t_n$ linearly independent over $\Q$, and general distances. For all $w\in W_n$ and all $I$ the number $1_I(wt)$ is not an integer, so no four directions are coplanar. For fixed directions an exchange acts on the numbers $h_j$ by a birational map, so for general distances all words are defined.

The curve of bidegree $(2,2)$ through the directions of $wc$ is unique. For $n\ge9$ this holds because two such curves meet in eight points. For $n=8$ a second curve would give $\sum e_i\sim2H$, that is, $\sum t_i\in\Z$. An equivalence of $wc$ with $w'c$ therefore induces an isomorphism of $E$ which preserves $\{a,b\}$. It has the form $u\mapsto\pm u+\delta$, and hence $w't\equiv\pm\pi wt+(\delta,\dots,\delta)$ modulo $L$ for a permutation $\pi$. By the independence of the $t_i$ this is an identity of linear maps, $w'=\pm\pi w$. An element of an infinite Coxeter group maps only finitely many positive roots to negative ones, so $-1\notin W_n$. Hence $w'\in S_nw$.

It remains to count the cosets $S_nw$ reached by at most $k$ exchanges. For $n=8$ the group $W_8$ acts on Euclidean space $\R^7$, the cosets correspond to the orbit of a vertex of an alcove with stabilizer $S_8$, this orbit is a finite union of translates of a lattice of rank $7$, and an exchange moves a point by a bounded distance. So the number grows like $k^7$. For $n\ge9$ the group $W_n$ is infinite and not affine. It contains a free group of rank two \cite{dH} and has exponential growth, and $S_n$ is finite.
\end{proof}

\section{Eight mirrors}\label{sec:eight}

\subsection{Directions}
\begin{proof}[Proof of \cref{thm:eight}\,\textup{(1)}, \textup{(2)}]
The function $\Sigma=\sum_{i=1}^8t_i$ satisfies $\ip\Sigma{1_I}=4-\frac12\cdot8=0$, so it is fixed by all exchanges. Let $T=t_1+\dots+t_4$ and $T'=t_5+\dots+t_8$. The exchange on $\{1,2,3,4\}$ changes $T'$ into $T'+2T$, so after the round
\[
t_i\mapsto t_i-\tfrac12T+\tfrac12(T'+2T)=t_i+\tfrac12\Sigma\ (i\le4),\qquad t_j\mapsto t_j+\tfrac12T-\tfrac12(T'+2T)=t_j-\tfrac12\Sigma\ (j\ge5).
\]
After $m$ rounds $t$ has changed by $\frac m2\Sigma\,(1,1,1,1,-1,-1,-1,-1)$. This vector lies in $L$ if and only if $x=\frac m2\Sigma$ satisfies $2x\in\Z$, and then the directions have returned.

Conversely, let a M\"obius transformation carry the directions after $m$ rounds to the original ones. For $\Sigma\in\Z$ there is nothing to show. For $\Sigma\notin\Z$ the curve $E$ of bidegree $(2,2)$ through the eight directions is unique, since a second one would give $\sum t_i\in\Z$. So the M\"obius transformation induces an automorphism $u\mapsto\zeta u+\delta$ of $E$, and
\[
\zeta(t_i+x)+\delta=t_i\ (i\le4),\qquad\zeta(t_j-x)+\delta=t_j\ (j\ge5).
\]
If $\zeta\ne1$, the first equation has at most two real solutions modulo $1$, but $t_1,\dots,t_4$ are four of them. So $\zeta=1$ and $\delta=-x=x$ in $E$, that is, $2x=m\Sigma\in\Z$.
\end{proof}

By \cref{thm:curve} the statement holds on every curve $E$: with $\eta=2(a+b)-\sum_{i=1}^8e_i\in\Pic^0(E)$ a round changes $e_i-\frac14(a+b)$ by $-\frac12\eta$ for $i\le4$ and by $\frac12\eta$ for $i\ge5$, and the directions return after $m$ rounds if and only if $m\eta=0$.

\begin{proposition}\label[proposition]{prop:octad}
The directions return after every round if and only if $e_1,\dots,e_8$ are the intersection points of the celestial sphere with two further quadrics in $\P^3$.
\end{proposition}
\begin{proof}
$\eta=0$ means $\sum e_i\sim2H$. Quadrics of $\P^3$ cut out the complete linear system $|2H|$ on $E$, and $E$ is the intersection of $\Sk_p$ with one quadric.
\end{proof}

\subsection{Distances}\label{sec:distances}
Let $n\ge6$ be arbitrary for the moment. Choose null vectors $n_i$ in a complement of $\R p$ in $p^\perp$ and write
\begin{equation}\label{eq:offset}
q_i=n_i-h_i\,p,\qquad h=(h_1,\dots,h_n).
\end{equation}
Another complement changes $h_i$ by $n_i\cdot x$ for a vector $x$. So for given directions the configuration is determined, up to conformal maps, by the point
\[
[h]\in\P(N)\cong\P^{n-5},\qquad N=\C^n/\{(n_1\cdot x,\dots,n_n\cdot x)\} .
\]
Let $\eps_i\in\P(N)$ be the image of the $i$th basis vector of $\C^n$.

\begin{lemma}\label[lemma]{lem:offsets}
The exchange $\sigma_I$ acts on $(\eps_1,\dots,\eps_n;[h])$ by the standard Cremona transformation of $\P^{n-5}$ with base points $\eps_j$, $j\notin I$, that is, by inversion of the $n-4$ coordinates with respect to these points.
\end{lemma}
\begin{proof}
Take $n_i=q_i$ for $i\in I$ and $n_j=\sum_{i\in I}\nu_{ji}q_i$ for $j\notin I$. Then $h_i=0$ for $i\in I$, the $\eps_j$ with $j\notin I$ are a basis of $N$, $h=\sum_{j\notin I}h_j\eps_j$, and the relation defined by $x=q^i$ is $\eps_i=-\sum_{j\notin I}\nu_{ji}\eps_j$. By \eqref{eq:rule} the exchange replaces $\nu_{ji}$ by $d_i/\nu_{ji}$ and $h_j$ by $-2/h_j$. So inversion of the coordinates carries $\eps_i$ to $\eps_i'$ and $[h]$ to $[h']$.
\end{proof}

Now let $n=8$, let $E$ be the curve through $e_1,\dots,e_8$, and assume that it is smooth.

\begin{proposition}\label[proposition]{prop:companion}
\begin{enumerate}
\item There is an embedding $E\subset\P(N)=\P^3$ with plane section $H^*\sim\sum_{i=1}^8e_i-H$ under which $e_i$ goes to $\eps_i$.
\item Let $Q$ be the quadric through $E$ and $[h]$, and let $X=\Bl_{\eps_1,\dots,\eps_8}Q$. The exchange $\sigma_I$ induces an isomorphism of $X$ with the corresponding surface for $\sigma_I(c)$, which respects the anticanonical curve $E$ and the point $[h]$ and acts on $\Pic X$ as the reflection in $H^*-\sum_{j\notin I}\eps_j$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The dual space $N^*$ consists of the $v\in\C^8$ with $\sum v_in_i=0$. Let $\varphi$ be a section of $\OO_E(\sum e_i-H)$. For a linear form $\ell$ on $\P^3$ the product $\varphi\ell$ is a function on $E$ with at most simple poles in the $e_i$. The residue theorem gives $\sum_i\operatorname{Res}_{e_i}(\varphi\ell\,du)=0$, that is, $\sum v_in_i=0$ for the residues $v_i$ of $\varphi$. This defines an injective map $H^0(E,\sum e_i-H)\to N^*$ of spaces of dimension $4$. The $i$th coordinate of $N^*$ is evaluation of $\varphi$ at $e_i$, which is the assertion on $\eps_i$.

(2) We write $\eps_j$ also for the exceptional curves of $X$. By \cref{lem:offsets} the exchange acts by inversion of four coordinates. Inversion maps a quadric $\sum c_{jk}x_jx_k=0$ through the four coordinate points to the quadric $\sum c_{jk}x_lx_m=0$, where $\{j,k,l,m\}$ is the complement of $I$. So $Q$ goes to the quadric through $E'$ and $[h']$. On $Q$ the inversion is given by the linear system $|3H^*-2\sum_{j\notin I}\eps_j|$, and $3H^*-2\sum\eps_j=H^*+2(H^*-\sum\eps_j)$ is the image of $H^*$ under the reflection.
\end{proof}

\begin{proof}[Proof of \cref{thm:eight}\,\textup{(3)}]
The surface $X$ is the blow-up of $\P^1\times\P^1$ in eight points of a smooth anticanonical curve. These are the surfaces of elliptic type in Sakai's classification \cite{Sa}. The Weyl group $W(E_8^{(1)})$ of the lattice $K_X^\perp$ acts on their family, and the elliptic Painlev\'e equation is the discrete dynamical system defined by a translation of this group. By \cref{prop:companion} the exchanges and permutations act on $(X,[h])$ by the reflections in $H^*-\sum_{j\notin I}\eps_j$ and $\eps_i-\eps_k$. They generate the stabilizer $W(E_7^{(1)})$ of the difference of the two rulings of $Q$. The roots of the two exchanges of a round have sum
\[
\Bigl(H^*-\sum_{j\ge5}\eps_j\Bigr)+\Bigl(H^*-\sum_{j\le4}\eps_j\Bigr)=-K_X ,
\]
so the round is the translation by the root $H^*-\sum_{j\ge5}\eps_j$. All roots of $E_8^{(1)}$ are conjugate modulo $\Z K_X$.
\end{proof}

The action of $W(\widetilde E_7)$ on eight points of $\P^3$ and on the pencil of quadrics through them is the system of Takenawa \cite{Ta}. Here it governs the distances, while the directions follow the explicit law of \cref{thm:eight}(2).

\begin{corollary}\label[corollary]{cor:conserved}
The space of configurations of eight mirrors up to conformal maps has dimension $13$. The modulus of $E$ and, up to sign, the classes
\[
a-b,\qquad \eta=2(a+b)-\sum_{i=1}^8e_i,\qquad F_1-F_2\in\Pic^0(E),
\]
where $F_1,F_2$ are the rulings of $Q$, are four independent quantities conserved by all exchanges.
\end{corollary}

The class $a-b$ is the position of the celestial sphere in the pencil of quadrics through the eight directions, and $F_1-F_2$ is the position of $Q$ in the pencil through $\eps_1,\dots,\eps_8$. The program \texttt{eight.py} computes the modulus and these two positions modulo $2^{61}-1$ and finds them unchanged along random words.

\begin{corollary}\label[corollary]{cor:qrt}
If the directions return after every round, then $[h]$ moves on an elliptic curve through $\eps_1,\dots,\eps_8$, by a translation of this curve.
\end{corollary}
\begin{proof}
In this case $\eta=0$ and $2H^*-\sum e_i\sim\sum e_i-2H\sim0$. Hence $-K_X$ is trivial on $E$, the anticanonical curves of $X$ form a pencil of elliptic curves, and a translation of $W(E_8^{(1)})$ acts on $X$ as an automorphism which maps every curve of the pencil to itself by a translation \cite{Sa}.
\end{proof}

\section{Nine mirrors and more}\label{sec:nine}

\begin{proof}[Proof of \cref{thm:entropy}]
The entropy of an automorphism of $\T^n$ is $\sum\log|\lambda_i|$ over the eigenvalues with $|\lambda_i|>1$ \cite{Bo}. The group $W_n$ preserves the form \eqref{eq:form}. For $n\le7$ it is finite, and for $n=8$ it acts on the radical trivially and on the quotient by a finite group, so all eigenvalues have modulus one. For $n\ge9$ the signature is $(n-1,1)$, and an isometry has at most one eigenvalue outside the unit circle. This proves the formula $\log\lambda(w)$.

Let $\beta(J)$ be the spectral radius of a Coxeter element of a tree diagram $J$. McMullen \cite{Mc1} proves $\lambda(w)\ge\beta(J)$ if $w$ is not conjugate into a proper parabolic subgroup of the irreducible group with diagram $J$, monotonicity of $\beta$ under inclusion of diagrams, and $\lambda(w)\ge1.17628\ldots$ whenever $\lambda(w)>1$. The connected subdiagrams of $T_{2,4,5}$ and $T_{2,4,6}$ which are neither finite nor affine are $T_{2,4,5}$ and $T_{2,4,6}$. So for $n=9,10$ the least value of $\lambda(w)>1$ is $\beta(T_{2,4,5})$. For $n\ge11$ the diagram $T_{2,4,n-4}$ contains $T_{2,3,7}$, whose Coxeter element has the characteristic polynomial of Lehmer.

The rule of \cref{fig:strands} for $n=9$ is the product of $\sigma$ with the cyclic permutation $s_1\cdots s_8$, a Coxeter element of $W_9$. Its characteristic polynomial on $\R^9$ is $(x+1)(x^8-x^5-x^4-x^3+1)$. For $n=11$ the product of $\sigma$ with the cyclic permutation of $q_2,\dots,q_{11}$ is a Coxeter element of the parabolic subgroup of type $T_{2,3,7}$, with characteristic polynomial $(x-1)(x^{10}+x^9-x^7-x^6-x^5-x^4-x^3+x+1)$ on $\R^{11}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:bernoulli}]
Let $\lambda=\lambda(w)>1$. Since $w$ preserves the lattice $L$ and a form of signature $(n-1,1)$, $\lambda$ is an algebraic integer whose conjugates are $\lambda^{-1}$ and numbers of modulus one. Its minimal polynomial $S$ has even degree $d$ and no root of unity as a root. The kernel $V_S\subset\R^n$ of $S(w)$ is a rational subspace of dimension $d$ on which the form is Lorentzian, since it contains the eigenvectors for $\lambda^{\pm1}$. On $\R^n/V_S$ the form is definite, so $w$ acts on the image of $L$ with finite order $m$.

Let $\T_S=V_S/(V_S\cap L)$. The automorphism $w^m$ acts trivially on $\T^n/\T_S$, so it maps every coset of $\T_S$ to itself. On a coset it is an affine map whose linear part does not have the eigenvalue $1$. It therefore has a fixed point and is conjugate by a translation to the automorphism $w^m$ of $\T_S$, which has no root of unity as an eigenvalue and is ergodic. Ergodic automorphisms of tori are Bernoulli shifts \cite{Ka}. The entropy is $m\log\lambda$ by \cref{thm:entropy}. The last assertion is the ergodic theorem on every coset, together with Fubini's theorem. For the queue with nine mirrors $S$ has degree $8$, and $w$ acts by $-1$ on $\R^9/V_S$.
\end{proof}

By the theorem of Ornstein \cite{Or} two Bernoulli shifts of equal entropy are isomorphic, so the directions of light among nine mirrors are measurably isomorphic to independent trials with the entropy of \cref{thm:entropy}. Smooth observables of the directions have exponentially decaying correlations \cite{Li} and satisfy the central limit theorem \cite{LB}. For eight mirrors the directions form a Kronecker sequence with rotation number $\frac12\Sigma$.

The distribution of a single mirror can be read off from the curve. If the function $t_i$ is not constant on $V_S$, then $t_i$ is uniformly distributed modulo $\frac12$. Translation by $\frac12$ comes from a M\"obius transformation, so the direction $z=\wp(t_i+\theta)$ has density
\[
|dt|=\frac{|dz|}{\sqrt{|4z^3-g_2z-g_3|}}
\]
along the curve of directions.

\section{All configurations}\label{sec:all}

We prove \cref{thm:all}. For $n\le7$ the group $W_n$ is finite and there is nothing to show, so let $n\ge8$.

\subsection{The space of directions}
Let $\mathcal D_n$ be the variety of $n$ points of $\P^1\times\P^1$ up to automorphisms of the factors, and put $N=n+1\ge9$. The blow-up of $\P^1\times\P^1$ in $e_1,\dots,e_n$ is the blow-up of $\P^2$ in $N$ points $p_1,\dots,p_N$, with line class and exceptional curves
\[
\ell=f_1+f_2-E_1;\qquad f_1-E_1,\ f_2-E_1,\ E_2,\dots,E_n .
\]
So $\mathcal D_n$ is birational to the variety of $N$ points of $\P^2$ up to projective maps. Denote the exceptional curves over $p_i$ by $\mathsf e_i$ and let $P=\Z\ell\oplus\bigoplus\Z\mathsf e_i$, $K=-3\ell+\sum\mathsf e_i$. The Weyl group $W(E_N)$ is generated by the permutations of the $\mathsf e_i$ and the reflection $s_0$ in $\ell-\mathsf e_1-\mathsf e_2-\mathsf e_3$. It acts on $N$-tuples of points by permutations and by the quadratic transformation with base points $p_1,p_2,p_3$. By \cref{cor:lift} the group $W_n$ acts on $\mathcal D_n$ through the stabilizer of $\alpha=f_1-f_2$ in $W(E_N)$. Since $K^\perp\otimes\Q$ is the sum of $\Q\alpha$ and the geometric representation of $W_n$, the spectral radius of $w\in W_n$ on $K^\perp$ is $\lambda(w)$.

Let $X$ be the quotient of $(\P^2)^N$ by $\mathrm{PGL}_3$ for the symmetric linearization. A tuple is stable if fewer than $N/3$ of its points coincide and fewer than $2N/3$ lie on a line. The other tuples have codimension at least $4$, so
\[
\operatorname{Cl}(X)\otimes\Q=\bigoplus_{i=1}^N\Q h_i ,
\]
where $h_i$ is the hyperplane class of the $i$th factor. Let $M$ be the blow-up of $X$ along the diagonals $p_i=p_j$, with exceptional divisors $E_{ij}$, after removal of a closed subset of codimension $2$ that contains the intersections of the diagonals and of the other divisors used below. Then
\[
\Pic(M)\otimes\Q=\bigoplus_i\Q h_i\oplus\bigoplus_{i<j}\Q E_{ij},\qquad\dim=\tfrac12N(N+1)=\dim\operatorname{Sym}^2(K^\perp\otimes\Q).
\]
A point of $M$ is a blow-up of $\P^2$ in $N$ points, two of which may be infinitely near, together with the classes $\ell,\mathsf e_1,\dots,\mathsf e_N$.

\begin{proposition}\label[proposition]{prop:sym}
The group $W(E_N)$ acts on $M$ by isomorphisms in codimension one, and
\begin{equation}\label{eq:sym}
x^2\longmapsto d\sum_{i=1}^Nm_ih_i-\sum_{i<j}m_im_jE_{ij},\qquad x=d\ell-\sum_{i=1}^Nm_i\mathsf e_i\in K^\perp,
\end{equation}
defines a $W(E_N)$-equivariant isomorphism $\operatorname{Sym}^2(K^\perp\otimes\Q)\to\Pic(M)\otimes\Q$.
\end{proposition}
\begin{proof}
For permutations the first claim is clear. Where $\ell-\mathsf e_1-\mathsf e_2-\mathsf e_3$ is not effective, $s_0$ replaces the classes $\ell,\mathsf e_i$ of a surface by the classes of another description of the same surface as a blow-up \cite{DO}, so it is an isomorphism there. Near a general point of the divisor where $p_1,p_2,p_3$ are collinear we take
\[
p_1=(1:0:0),\quad p_2=(0:1:0),\quad p_3=(1:1:\epsilon),\quad p_j=(x_j:y_j:1)\quad(j\ge4).
\]
The quadratic transformation $p_j\mapsto(\det(p_2p_3p_j)^{-1}:\det(p_1p_3p_j)^{-1}:\det(p_1p_2p_j)^{-1})$, followed by a linear map, is
\[
(\epsilon;x_j,y_j)\longmapsto\Bigl(-\epsilon;\ \frac{x_j}{1-\epsilon x_j},\ \frac{y_j}{1-\epsilon y_j}\Bigr).
\]
It is regular at $\epsilon=0$ and is the identity there.

The map \eqref{eq:sym} is linear on $\operatorname{Sym}^2$. For the roots
\begin{equation}\label{eq:smallroots}
r=\mathsf e_i-\mathsf e_j\longmapsto E_{ij},\qquad r=\ell-\mathsf e_i-\mathsf e_j-\mathsf e_k\longmapsto h_i+h_j+h_k-E_{ij}-E_{ik}-E_{jk}
\end{equation}
the image is the class of the divisor $D_r=D_{-r}\subset M$ on which $r$ or $-r$ is effective: the determinant of three points has degree one in each of them and vanishes to first order when two of them coincide. The classes \eqref{eq:smallroots} span $\Pic(M)\otimes\Q$, so \eqref{eq:sym} is surjective, and it is an isomorphism because the dimensions agree. In particular the squares of these roots span $\operatorname{Sym}^2$.

Equivariance under permutations is clear. For $s_0$ it is enough to check it on the roots \eqref{eq:smallroots}, where $s_0^*D_r=D_{s_0r}$. The reflection $s_0$ maps this set of roots to itself up to sign, with the exception of
\[
s_0(\ell-\mathsf e_i-\mathsf e_j-\mathsf e_k)=2\ell-\mathsf e_1-\mathsf e_2-\mathsf e_3-\mathsf e_i-\mathsf e_j-\mathsf e_k\qquad(i,j,k\ge4).
\]
Here $D_{s_0r}$ is the locus where six points lie on a conic. Its equation has degree $2$ in each of the six points and vanishes to first order when two of them coincide, so its class is $2\sum h_i-\sum E_{ij}$ over the six points. This is the image of $(s_0r)^2$ under \eqref{eq:sym}.
\end{proof}

\begin{corollary}\label[corollary]{cor:degree}
Let $r=d\ell-\sum m_i\mathsf e_i$ be a real root with $d>0$. The tuples $(p_1,\dots,p_N)$ for which $r$ is effective form a hypersurface of degree $dm_i$ in $p_i$, with multiplicity $m_im_j$ along $p_i=p_j$.
\end{corollary}
\begin{proof}
All real roots are conjugate, and $w^*D_r=D_{w^{-1}r}$. So the class of $D_r$ is the image of $r^2$.
\end{proof}

\begin{proposition}\label[proposition]{prop:dir}
The first dynamical degree of $w\in W_n$ on $\mathcal D_n$ is $\lambda(w)^2$.
\end{proposition}
\begin{proof}
Let $A$ be a multiple of $\sum h_i$ which is very ample on $X$. Since $w$ is an isomorphism in codimension one on $M$, the class of $(w^k)^*A$ on $M$ is $(w^*)^kA$, and the degree of $w^k$ on $X$ is given by the components of this class along the $h_i$. By \cref{prop:sym} the eigenvalues of $w^*$ on $\Pic(M)$ are the products of two eigenvalues of $w^{\pm1}$ on $K^\perp$. So the first dynamical degree is at most $\lambda(w)^2$.

For the lower bound let $\lambda(w)>1$. The eigenvector $v$ of $w^{-1}$ for $\lambda(w)$ is isotropic and satisfies $v\cdot\ell\ne0$. The real roots span $K^\perp$, so there is a real root $r$ for which the coefficient $d_k$ of $\ell$ in $w^{-k}r$ grows like $\lambda(w)^k$. By \cref{cor:degree} the divisor $(w^k)^*D_r=D_{w^{-k}r}$ has total degree $d_k\sum m_i=3d_k^2$, which is at most a constant times the degree of $w^k$.
\end{proof}

\begin{example}\label[example]{ex:degrees}
For $n=9$ the nine directions are nine general points of $\P^3$, which lie on one quadric. The analogue of \eqref{eq:sym} holds with the plane class in place of $\ell$, and roots $d\ell-\sum m_i\mathsf e_i$ satisfy $2d^2-\sum m_i^2=-2$ and $4d=\sum m_i$. Along the queue of \cref{fig:strands} the degree of a cross ratio of the directions, as a function of the nine points, is
\[
8,\ 24,\ 56,\ 72,\ 144,\ 248,\ 408,\ 624,\ \dots
\]
with growth rate $(1.28063\ldots)^2=1.64003\ldots$. For $n=11$ let the coordinates $z_i,w_i$ of the directions in $\P^1\times\P^1$ depend linearly on a parameter. Along the word of \cref{thm:entropy} for eleven mirrors, the version of \cref{cor:degree} for $\P^1\times\P^1$, with degrees $am_i$ and $bm_i$ for the root $af_1+bf_2-\sum m_iE_i$, gives for a cross ratio of four of the $z_i$ the degrees
\[
6,\ 10,\ 18,\ 42,\ 78,\ 158,\ 298,\ \dots
\]
with growth rate $1.38363\ldots$, the square of Lehmer's number. Interpolation of these rational functions modulo $2^{61}-1$ gives the same numbers (programs \texttt{degree.py} and \texttt{degree11.py}).
\end{example}

\subsection{Distances}
\begin{proof}[Proof of \cref{thm:all}]
Let $\mathcal C_n$ be the variety of configurations up to conformal maps. By \cref{sec:distances} the projection $\mathcal C_n\to\mathcal D_n$ has the fibres $\P(N)\cong\P^{n-5}$, and by \cref{lem:offsets} the group acts on the fibres by standard Cremona transformations which respect the $n$ points $\eps_i$. These transformations are isomorphisms in codimension one between blow-ups of $\P^{n-5}$ in $n$ points. They act on $\Z H\oplus\bigoplus\Z\eps_i$ by the reflections in $H-\sum_{j\notin I}\eps_j$ for the form with $H^2=n-6$ and $\eps_i^2=-1$ \cite{DO,Mu}. The roots span the geometric representation of $W_n$, and $W_n$ acts trivially on the quotient. The degree of $w^k$ on a general fibre is the coefficient of $H$ in the image of $H$, so the relative first dynamical degree of $w$ is $\lambda(w)$. By the formula of Dinh and Nguy\^en \cite{DN} the first dynamical degree on $\mathcal C_n$ is
\[
\max\bigl(\lambda(w)^2,\lambda(w)\bigr)=\lambda(w)^2 .
\]
The least values follow from \cref{thm:entropy}.
\end{proof}

\section{Causality}\label{sec:causal}

Write $x<y$ if $y-x$ is a nonzero future null vector and $x\ll y$ if it is future timelike. We use two facts on $\R^{1,3}$. If $x\ll y$ and $y<z$ or $y\ll z$, then $x\ll z$, and the same with the order reversed. If $x<y<z$, then $x\ll z$ unless $x,y,z$ lie on one light ray.

\begin{proposition}\label[proposition]{prop:arrow}
Let $c=(p;q_1,\dots,q_n)$ be a general configuration of finite events with $p\ll p_I$.
\begin{enumerate}
\item $p<q_i<p_I$ for $i\in I$.
\item If $j\notin I$ and $q_j<p$, then $q_j'<p_I$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $w=p_I-p$ and $v=q_i-p$. From $v\cdot v=0=(v-w)\cdot(v-w)$ we get $v\cdot w=\frac12w\cdot w>0$ and $(w-v)\cdot w=\frac12w\cdot w>0$. A null vector with positive product with a future timelike vector is future.

(2) Suppose $p_I<q_j'$. Then $q_j<p\ll p_I<q_j'$, so $q_j\ll q_j'$. For $i\in I$ let $p_i$ be the second event belonging to $(I\setminus\{i\})\cup\{j\}$. It is joined by light to $q_j$ and to $q_j'$. If $p_i<q_j$, then $p_i\ll q_j'$, and if $q_j'<p_i$, then $q_j\ll p_i$. Both are impossible, so
\[
q_j<p_i<q_j' .
\]
Let $k\in I\setminus\{i\}$. The events $p_i$ and $q_k$ are joined by light.
\begin{itemize}
\item If $q_k<p_i$, then $q_j<p<q_k<p_i$ and $q_j<p_i$. So $q_j,p,q_k$ lie on one light ray, and $q_j$ and $q_k$ have the same direction seen from $p$.
\item If $p_i<q_k$, then $p_i<q_k<p_I<q_j'$ and $p_i<q_j'$. So $q_k,p_I,q_j'$ lie on one light ray, and $q_k$ and $q_j'$ have the same direction seen from $p_I$.
\end{itemize}
Both contradict the independence of the directions. Hence $q_j'<p_I$.
\end{proof}

A mirror which has been used is in the past of the new emission event, and mirrors in the past stay in the past.

\begin{proof}[Proof of \cref{thm:causal}]
The conditions on $c_0,\dots,c_m$ are open, so we may assume that $c_0$ is general. Let $c_{k+1}=\sigma_{I_k}(c_k)$, and let $R_k$ be the set of indices $j$ with $p(c_k)<q_j(c_k)$. By \cref{prop:arrow}(1), $I_k\subset R_k$ and $I_k\cap R_{k+1}=\emptyset$. By \cref{prop:arrow}(2), $R_{k+1}\subset R_k$. So $|R_{k+1}|\le|R_k|-4$ and $4m\le|R_0|\le n$.

For the existence of chains with $n=4m$ we use induction on $m$. Suppose that $c$ starts a chain of $m-1$ steps with $4(m-1)$ reflection events, all in the future of $p$. Add four general events on the past light cone of $p$, near the vertices of a regular tetrahedron at equal distances, so that their second event is $\ll p$. The exchange on these four gives a configuration $c_0$ with $p(c_0)\ll p$. By \cref{prop:arrow} with the time reversed, all its $4m$ reflection events are in the future of $p(c_0)$. The exchange on the same four events leads from $c_0$ back to $c$ with the four added events, and the chain continues as before, because $q_j'$ depends only on $p$, $q_j$ and the $q_i$ with $i\in I$. Further mirrors can be added in general position.
\end{proof}

\begin{proposition}[Distances]\label[proposition]{prop:distances}
Let $p=(-1,0)$, $p_I=(1,0)$, $q_i=(0,u_i)$ with unit vectors $u_i\in\R^3$, $i\in I$, and
\[
q_j=p+\rho\,(1,u),\qquad q_j'=p_I+\rho'(1,u') .
\]
Let $(1,u)=\sum_{i\in I}x_i(1,u_i)$ and $d_i=(G^{-1})_{ii}$ with $G=(1-u_i\cdot u_k)_{i,k\in I}$. Then
\begin{equation}\label{eq:distances}
\Bigl(1-\frac1\rho\Bigr)\Bigl(1+\frac1{\rho'}\Bigr)\sum_{i\in I}\frac{d_i}{x_i}=1 .
\end{equation}
For all $u$ in general position the sum $\sum d_i/x_i$ is negative or at least $1$.
\end{proposition}
\begin{proof}
Let $\epsilon=\sum d_i/x_i$. Translate $p$ to the origin, so that $p_I=(2,0)$, $q_i=(1,u_i)$, $q_j=\rho(1,u)$. In \eqref{eq:lift} the vector $X(p_I)$ has product $-2$ with $X(p)$, so $-\frac12X(p_I)$ is the normalized one. From \eqref{eq:qj} we get $\nu_i=\rho x_i$ and $h=\sum\nu_i-1=\rho-1$, since $\sum x_i=1$. In \eqref{eq:closing} the coefficient of $e_0$ is $-\frac12+\frac h{2\rho}\epsilon$, and the first component of the vector in $\R^{1,3}$ is $-1+\frac h{2\rho}\epsilon$. Their quotient is the time $2+\rho'$ of $q_j'$, so
\[
1+\rho'=\Bigl(1-\frac h\rho\epsilon\Bigr)^{-1},\qquad 1+\frac1{\rho'}=\Bigl(\frac h\rho\epsilon\Bigr)^{-1}=\Bigl(\bigl(1-\tfrac1\rho\bigr)\epsilon\Bigr)^{-1} .
\]
If $0<\epsilon<1$, then for some $\rho<0$ we have $0<(1-\frac1\rho)\epsilon<1$ and $\rho'>0$, which contradicts \cref{prop:arrow}(2).
\end{proof}

\section{Mobility}\label{sec:mobility}

\begin{proof}[Proof of \cref{thm:mobility}]
Let $N=12,44,632$ be the number of events and $f:\R^{4N}\to\R^{n|W_n|/n!}$ the map whose components are $(x-y)\cdot(x-y)$ for the rays. The configurations $(p;q_1,\dots,q_n)$ form a manifold of dimension $4+3n$, and each determines its network, so $f^{-1}(0)$ contains a manifold of dimension $3n+4$ through every general network. Hence $\rk df\le4N-3n-4$ there. The entries of $df$ are rational functions of $c$ with coefficients in $\Z[\frac12]$. For one configuration over the field with $2^{61}-1$ elements elimination gives
\[
\rk df=29,\ 154,\ 2503=4N-3n-4\qquad(n=5,6,7)
\]
(program \texttt{mobility.py}). The rank over $\Q$ of the general matrix is at least the rank at a point of its reduction. So equality holds in general, $\ker df$ is the tangent space of the family, and $f^{-1}(0)$ is a manifold of dimension $3n+4$ near a general network.
\end{proof}

A framework is called overconstrained if its bars outnumber the coordinates left after the rigid motions. Here $4N-15=33$, $161$, $2{,}513$ against $30$, $192$, $4{,}032$ rays. By this count the networks for $n=6,7$ would be rigid. They move with $7$ and $10$ parameters besides the conformal group.

\section{The vector bundle}\label{sec:bundle}

Let $\tw$ be the twistor space, $\dim \tw=4$ and $\V_\C=\Lambda^2\tw$. Events are two-dimensional subspaces of $\tw$, and distinct events are joined by light if and only if the subspaces intersect. Fix a general configuration $c=(p;q_1,\dots,q_n)$, $n\ge5$, and put $A=p\subset \tw$ and $B=\tw/p$. The direction of $q_i$ is the pair
\[
e_i=(a_i,b_i)\in\P(A)\times\P(B),\qquad a_i=q_i\cap p,\quad b_i=(q_i+p)/p .
\]
Let $S$ be the blow-up of $\P(A)\times\P(B)$ in $e_1,\dots,e_n$, with rulings $f_1,f_2$, where $\OO(f_1)$ and $\OO(f_2)$ are the pull-backs of $\OO_{\P(A)}(1)$ and $\OO_{\P(B)}(1)$, exceptional curves $E_1,\dots,E_n$ and
\[
K=-2f_1-2f_2+\sum E_i,\qquad \alpha=f_1-f_2,\qquad C_i=f_1-E_i .
\]
Here $C_i$ is the proper transform of the line $\{a_i\}\times\P(B)$.

\subsection{Construction}
For $(a,b)\in\P(A)\times\P(B)$ let $\tilde b\subset \tw$ be the preimage of $b$. The spaces $\tilde b/a$ form a bundle $R$ of rank two with
\begin{equation}\label{eq:M}
0\to A/a\to R\to b\to0,\qquad A/a\cong\OO(f_1),\quad b\cong\OO(-f_2),
\end{equation}
and $\P(\tilde b/a)$ is the light ray through $p$ with direction $(a,b)$. On $S$ let $V'\subset R$ be the subsheaf of sections whose values on $E_i$ lie in $q_i/a_i$, and put
\[
V=V'\otimes\OO(f_1+f_2).
\]
Since $q_i\ne p$, the line $q_i/a_i$ is different from $A/a_i$. So \eqref{eq:M} induces the exact sequence
\begin{equation}\label{eq:V}
0\to\OO(-K-f_2)\to V\to\OO(f_1)\to0,\qquad c_1(V)=-K+\alpha,\quad c_2(V)=1 .
\end{equation}
Up to equivalence $c$ is determined by $S$ and the class of \eqref{eq:V} in $\P H^1(S,\OO(-K-f_1-f_2))$, which is the class of the offsets $(h_1,\dots,h_n)$ modulo $H^0(\OO(f_1+f_2))\cong\C^4$.

\begin{lemma}\label[lemma]{lem:T}
\begin{enumerate}
\item $H^1(S,V(K+\alpha))\cong \tw$, up to a one-dimensional factor, and the subspace $H^1(S,\OO(2\alpha-f_1))$ given by \eqref{eq:V} is $p$.
\item The kernel of $\tw\to H^1(C_i,V(K+\alpha)|_{C_i})$ is $q_i$.
\item Let $f$ be a class for which there is an exact sequence $0\to\OO(-K+\alpha-f)\to V\to\OO(f)\to0$, where $f$ and $f-\alpha$ are the rulings of a second description of $S$ as a blow-up of $\P^1\times\P^1$. Then $p_f=\ker\bigl(\tw\to H^1(S,\OO(f+K+\alpha))\bigr)$ is an event. If $C$ is an exceptional curve with $C\cdot\alpha=-1$ and $C\cdot f=0$, then $q_C=\ker\bigl(\tw\to H^1(C,V(K+\alpha)|_C)\bigr)$ is an event and $p_f\cap q_C\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We have $V(K+\alpha)=V'(\sum E_i-2f_2)$. By construction $V'(\sum E_i)$ contains $R$, with quotient $\bigoplus\OO_{E_i}(-1)$, which has no cohomology. So $H^1(S,V(K+\alpha))=H^1(R(-2f_2))$. The sequences
\[
0\to a\to\tilde b\to R\to0,\qquad 0\to\tilde b\to \tw\otimes\OO\to B/b\to0,\qquad B/b\cong\OO(f_2),
\]
twisted by $-2f_2$, give $H^1(R(-2f_2))=\tw\otimes H^1(\P(B),\OO(-2))$, because $a(-2f_2)=\OO(-f_1-2f_2)$ and $\OO(-f_2)$ have no cohomology. The subbundle $A/a$ of $R$ contributes $A\otimes H^1(\P(B),\OO(-2))$.

(2) On the line $\{a_i\}\times\P(B)$ the same computation gives $H^1(R(-2f_2)|)=\tw/a_i$. The restriction of $V'(\sum E_k)$ to $C_i$ consists of sections of $R|$ which may have a simple pole at $b_i$ with polar part in $q_i/a_i$. This divides $\tw/a_i$ by $q_i/a_i$.

(3) Write $g=f-\alpha$. Then $f\cdot g=1$, $f^2=g^2=0$, $f\cdot K=g\cdot K=-2$, $f\cdot\alpha=-1$ and $g\cdot\alpha=1$. The classes $f,g$ are nef. From $f\cdot(2\alpha-f)=-2$ and $g\cdot(K-2\alpha+f)=-3$ the sheaf $\OO(2\alpha-f)$ has neither $H^0$ nor $H^2$, and $\chi=-2$. From $f\cdot(f+K+\alpha)=-3$ and $g\cdot(-f-\alpha)=-2$ the same holds for $\OO(f+K+\alpha)$. So the sequence $0\to2\alpha-f\to V(K+\alpha)\to f+K+\alpha\to0$ gives $0\to\C^2\to \tw\to\C^2\to0$.
On $C$ both ends of the sequence for $V$ have degree zero, so $V|_C$ is trivial and $H^1(C,V(K+\alpha)|_C)=H^1(\P^1,\OO(-2))^2=\C^2$. The map from $\tw$ is onto because $H^2(S,V(K+\alpha-C))=0$, by the products of $g$ with $K-2\alpha+f+C$ and $-f-\alpha+C$, which are $-2$ and $-1$. Finally $V\to\OO(f)$ restricts to a surjection $V|_C\to\OO_C$, so $\tw/p_f$ and $\tw/q_C$ have the common quotient $H^1(C,\OO(-2))=\C$. Hence $p_f+q_C\ne \tw$ and $p_f\cap q_C\ne0$.
\end{proof}

\subsection{Exchanges}
Let $|I|=4$, $\beta=f_1+f_2-\sum_{i\in I}E_i$, and let $r_\beta(D)=D+(D\cdot\beta)\beta$ be the reflection in $\beta$. By \cref{cor:lift} the surface $S$ is in a second way a blow-up of $\P^1\times\P^1$, with
\[
f_1'=f_1+\beta,\quad f_2'=f_2+\beta,\quad E_i'=E_i+\beta\ (i\in I),\quad E_j'=E_j\ (j\notin I).
\]
This is $r_\beta$, and it fixes $K$ and $\alpha$.

\begin{lemma}\label[lemma]{lem:quotient}
$\Hom(V,\OO(f_1'))$ is one-dimensional, and its generator $\varphi$ is surjective with kernel $\OO(-K-f_2')$.
\end{lemma}
\begin{proof}
The four directions are not coplanar, so $H^0(\OO(\beta))=0$. Since $\chi(\OO(\beta))=1+\frac12\beta^2=0$ and $H^2=0$, also $H^1(\OO(\beta))=0$. Apply $\Hom(\cdot,\OO(f_1'))$ to \eqref{eq:V}:
\[
\Hom(V,\OO(f_1'))\cong H^0\bigl(\OO(f_1'+K+f_2)\bigr)=H^0\Bigl(\OO\Bigl(\sum_{j\notin I}E_j\Bigr)\Bigr)=\C .
\]
So $\varphi$ is surjective outside $\bigcup_{j\notin I}E_j$. On $E_j$ it kills $\OO(-K-f_2)$ and factors through a constant $\gamma_j:\OO(f_1)|_{E_j}=\OO\to\OO=\OO(f_1')|_{E_j}$. It remains to show $\gamma_j\ne0$.

Let $p^*=\ker\bigl(\tw\to H^1(S,\OO(f_1'+K+\alpha))\bigr)$. The composition $\OO(2\alpha-f_1)\to V(K+\alpha)\to\OO(f_1'+K+\alpha)$ is multiplication by the section of $\OO(\sum_{j\notin I}E_j)$. Its cokernel is $\bigoplus\OO_{E_j}(-1)$, so it is an isomorphism on $H^1$, and $p\cap p^*=0$. For $i\in I$ we have $C_i\cdot f_1'=0$, and $\varphi|_{C_i}\ne0$ because the section of $\OO(\sum_{j\notin I}E_j)$ does not vanish on $C_i$. As in \cref{lem:T}(3), $p^*\cap q_i\ne0$. So $p^*$ is the second event $p_I$. If $\gamma_j=0$, then $\varphi$ is a map $V\to\OO(f_1'-E_j)$ with the same $p^*$, since $\OO_{E_j}(f_1'+K+\alpha)$ has no cohomology. The bundle $\OO(f_1'-E_j)$ has degree zero on $C_j$, and the map is not zero there. Then $p_I\cap q_j\ne0$ by the same argument, which is excluded for a general configuration.
\end{proof}

\begin{proof}[Proof of \cref{thm:bundle}]
By \cref{lem:quotient} the bundle $V$ has a sequence \eqref{eq:V} with respect to $f_1',f_2',E_i'$. It is therefore the bundle of a configuration $c''=(p'';q_1'',\dots,q_n'')$ in the same space $\tw$, where $p''=p_{f_1'}$ and $q_i''=q_{C_i'}$ with $C_i'=f_1'-E_i'$. We show $c''=\sigma_I(c)$. The proof of \cref{lem:quotient} gives $p''=p_I$. For $i\in I$ we have $C_i'=C_i$, so $q_i''=q_i$. For $j\notin I$ and $i\in I$ let $f^{(i)}$ be the class $f_1'$ belonging to the set $(I\setminus\{i\})\cup\{j\}$. Then $p_{f^{(i)}}$ is the second event of this set, and
\[
C_j'\cdot f^{(i)}=\Bigl(2f_1+f_2-\sum_{k\in I}E_k-E_j\Bigr)\cdot\Bigl(2f_1+f_2-\sum_{k\in I}E_k+E_i-E_j\Bigr)=4-3-1=0 .
\]
By \cref{lem:T}(3) the event $q_j''$ is joined by light to $p_I$ and to all these second events. So $q_j''=q_j'$.

Hence $c$ and $\sigma_I(c)$ have the same $S$ and $V$, and by induction this holds for the network. Its emission events are the $p_f$ for $f\in W_nf_1$, and its reflection events are the $q_C$ for $C\in W_nC_1$, where $W_n$ acts on $\Pic S$ by the reflections $r_\beta$ and the permutations of the $E_i$.
\end{proof}

For $n=5,6,7$ the surface $S$ is a del Pezzo surface of degree $3,2,1$, and $W_n$ is the stabilizer of the root $\alpha$ in $W(E_6)$, $W(E_7)$, $W(E_8)$. For a configuration in real Minkowski space complex conjugation interchanges $f_1$ and $f_2$ and fixes the $E_i$, so it acts on $\Pic S$ as the reflection in $\alpha$. The exceptional curves with $C\cdot\alpha=0$ are real; there are $15$, $32$ and $126$ of them. The $6$, $12$ and $56$ reflection events are the exceptional curves with $C\cdot\alpha=-1$, and complex conjugation carries them to those with $C\cdot\alpha=1$. For five mirrors $S$ is a real cubic surface with $15$ real lines, and the six reflection events and their complex conjugates form a double-six on $S$.

\section{An open question}\label{sec:open}

Consider a finite set of lines in $\P^3$ with prescribed incidences. Whenever one of the lines meets four of the others, it can be exchanged for the second transversal of these four, and compositions of such exchanges define birational maps between varieties of line configurations.

\begin{question}
Is the first dynamical degree of every birational self-map obtained in this way equal to $1$ or at least Lehmer's number?
\end{question}

For birational maps of surfaces Blanc and Cantat \cite{BC} proved that Lehmer's number is the least dynamical degree larger than $1$. For $n$ lines with a common transversal the least value larger than $1$ is the square of Lehmer's number by \cref{thm:all}.

\section*{Programs}
The ancillary programs compute modulo $2^{61}-1$ unless stated otherwise. They verify the statements of the paper as follows: \texttt{dimension.py} \cref{thm:dim} for $2\le s\le9$; \texttt{events.py} the networks for $n\le7$ with all light rays (\cref{thm:group}); \texttt{counts.py} the numbers \eqref{eq:counts}; \texttt{mirror.py} \cref{cor:mirror}; \texttt{mobility.py} the ranks of \cref{thm:mobility}; \texttt{eight.py} and \texttt{octad.py} \cref{cor:conserved,cor:qrt}; \texttt{salem.py} the characteristic polynomials of \cref{thm:entropy}; \texttt{degree.py} and \texttt{degree11.py} the degrees of \cref{ex:degrees}; \texttt{causality.py} \cref{prop:arrow,prop:distances} and chains with $4$, $8$, $12$ and $16$ mirrors, in floating point; \texttt{sky\_linear.py} the linear law for random words, computed with $40$ digits; \texttt{relay.py} the linear law for the queue in $\R^{1,3}$ with $7$, $8$, $9$ and $11$ mirrors, where $60$ exchanges computed with $500$ digits agree with \eqref{eq:law} to more than $470$ digits.

\end{document}